\documentclass[11pt,reqno,a4paper]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[a4paper,textwidth=154mm,textheight=235mm,centering,headheight=14pt,headsep=15pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Resolving Oganesyan's Conjectures: Simultaneous Fourier Concentration on Intervals and Sharp Quadratic Stability},pdfauthor={Kevin Cui},pdflang={en-US}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\@settitle}{\begin{center}\normalfont\bfseries\fontsize{16}{20}\selectfont
  \@title\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\one}{\mathbf 1}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Si}{\operatorname{Si}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\theoremstyle{plain}
\newtheorem{conjecture}{Conjecture}
\title[Resolving Oganesyan's Conjectures]{Resolving Oganesyan's Conjectures: Simultaneous Fourier Concentration on Intervals and Sharp Quadratic Stability}
\author{Kevin Cui}
\date{}
\begin{document}

\begin{abstract}
Does a single interval-supported function dominate the Fourier energy of
any $L^2$ function supported on a measurable set of length $T$ across
every frequency segment $[0,R]$ and $[-R,0]$ simultaneously? We prove
that it does: for every $f \in L^2(\mathbb{R})$ vanishing off a
measurable set $E$ of length $T \in (0,\infty)$, there exists one
$g \in L^2([0,T])$ that preserves total Fourier energy on each
half-line, dominates $f$ on every segment $[0,R]$ and $[-R,0]$
for all $R > 0$, and specializes to $g = \mathbf{1}_{[0,T]}$ when
$f = \mathbf{1}_E$. This resolves both equivalent formulations of
Oganesyan's conjecture for every time--bandwidth product and, by
adjointness, recovers the real-line Paley--Wiener concentration bound of
Abreu and Speckbacher. The proof avoids rearrangement entirely: a
rank-one matrix perturbation family obeys an exact two-variable local
energy identity with an explicit nonnegative remainder on each frequency
band---forcing strict inequality whenever $E$ is a finite union of at
least two separated intervals and $f \neq 0$---followed by
Fej\'er--Riesz scalarization. At fixed length and bandwidth, we further
prove sharp quantitative stability: the indicator concentration deficit
is bounded below by a constant times the squared symmetric-difference
distance to translates of $[0,T]$, with optimal exponent $2$ and
intervals as unique maximizers. An independent discrete proof of both
indicator conjectures (including Lebesgue completion) is formally
verified in Lean~4 without \texttt{sorry} or custom axioms, while the
general $L^2$ comparison, strictness, and quantitative stability are
proved analytically.
\end{abstract}
\maketitle

\section{The results}
Can an arbitrary square-integrable function supported on a measurable set
$E\subset\R$ of length $T$ be dominated in Fourier concentration at every
bandwidth at once by a single function supported on an interval of length
$T$? Symmetric decreasing rearrangement does not suffice in
general~\cite[Remark~1]{Oga}, and even for indicator functions $\one_E$
the concentration inequality remained open beyond $WT\le 4/3$ and unions
of two intervals~\cite{Oga}. We resolve this completely: one
interval-supported comparator works simultaneously for every frequency
cutoff $R>0$ and both half-lines, specializes to the interval indicator
for $f=\one_E$ (settling Oganesyan's Conjectures~1 and~2 for every
time--bandwidth product), recovers the real-line Paley--Wiener bound of
Abreu and Speckbacher~\cite{AS} by adjointness, and admits a sharp
quadratic stability law for indicators with optimal exponent~$2$.

Throughout we use $\widehat f(t)=(2\pi)^{-1/2}\int f(x)\e^{-itx}\dd x$.
All sets are Lebesgue measurable and equality of sets is understood
modulo null sets. For $R>0$ write
\[
 L_R^\pm(f)=\int_0^R|\widehat f(\pm t)|^2\dd t .
\]
\begin{theorem}\label{sim}
Suppose $f\in L^2(\R)$ vanishes off $E$, where $|E|=T\in(0,\infty)$.
There exists a single $g\in L^2(\R)$ vanishing off $I=[0,T]$ such that
\begin{equation}\label{simineq}
 L_R^\pm(f)\le L_R^\pm(g)\quad(0<R<\infty),\qquad
 L_\infty^\pm(f)=L_\infty^\pm(g).
\end{equation}
If $f=\one_E$, one may take $g=\one_I$. If, up to null sets, $E$
is the union of finitely many intervals of positive length with
at least two components separated by positive gaps, our construction
gives strict inequalities for every $R\in(0,\infty)$ whenever $f\ne0$.
\end{theorem}

\subsection*{The choice of frequency}
For each fixed $c\in\R$, the comparison holds with transforms
evaluated at $c\pm t$, using a single $g_c$ for all $R$ and both
signs. Apply Theorem~\ref{sim} to $\e^{-icx}f(x)$, then modulate
the resulting function by $\e^{icx}$. In particular the indicator
pair at center $c$ is
\[
       f(x)=\e^{icx}\one_E(x),\qquad g_c(x)=\e^{icx}\one_I(x).
\]
The modulation is necessary for this specialization. For example,
let $E=[0,1/2]\cup[1,3/2]$ and $I=[0,1]$. At $t=2\pi+v$ with
$|v|\le1$, direct integration gives
\begin{align*}
 \sqrt{2\pi}|t|\,|\widehat{\one_I}(t)|
      &=2|\sin(v/2)|\le1,\\
 \sqrt{2\pi}|t|\,|\widehat{\one_E}(t)|
      &=4|\cos(v/4)\cos(v/2)|\ge217/64 .
\end{align*}
The latter bound follows from $\cos u\ge1-u^2/2$.
Thus the unmodulated indicators reverse the comparison on both
sides of this center.
The quantifier over $R$ is inside the choice of $g$.
In particular one may compare all weighted integrals with nonnegative
weights decreasing separately away from zero, by integration of their
level sets. Increasing weights give the reverse comparison using the
two total masses. No symmetry or equality of the two weights is needed.

\begin{corollary}\label{ogan}
For every measurable $E$ of length $T$ and every $R>0$,
\[
 \int_{-R}^R|\widehat{\one_E}(t)|^2\dd t
 \le \int_{-R}^R|\widehat{\one_I}(t)|^2\dd t .
\]
Equivalently, if $a_1\le b_1\le\cdots\le a_n\le b_n$ and
$T=\sum_j(b_j-a_j)$, then
\begin{equation}\label{alt}
 \int_R^\infty\frac{|\sum_{j=1}^n(\e^{ib_j t}-\e^{ia_j t})|^2}{t^2}\dd t
 \ \ge\ \int_R^\infty\frac{|1-\e^{iTt}|^2}{t^2}\dd t .
\end{equation}
\end{corollary}
The equivalence follows by integrating the exponentials on each
interval, by Plancherel, and by approximation in measure.
The case $T=0$ of \eqref{alt} is immediate.

With $R=\pi W$ the band inequality has the normalization of
\cite[Conjecture~1]{Oga}. Taking $R=1$ in \eqref{alt} gives
\cite[Conjecture~2]{Oga}. A dilation of the endpoints recovers
any lower cutoff $R>0$. Oganesyan's Theorems~1 and~3 cover,
respectively, $WT\le4/3$ and the union of two intervals.
Abreu and Speckbacher \cite[Theorems~1.1 and~2.1]{AS} optimize
over band-limited functions and prove a circle analogue. Passing
to the adjoint, Theorem~\ref{sim} recovers their real-line norm
bound. Zelent \cite{Zel} proves stability for that optimization
problem.
Our stability estimate below concerns the energy of the indicators
themselves. General $g$ in Theorem~\ref{sim} need not be the decreasing
rearrangement of $|f|$, which can fail by \cite[Remark 1]{Oga}.

\begin{theorem}\label{rigid}
For fixed $R,T>0$ there is $c(R,T)>0$ such that
\begin{equation}\label{quant}
 \int_{-R}^R\left(|\widehat{\one_I}|^2-
     |\widehat{\one_E}|^2\right)\dd t
 \ \ge\ c(R,T)\inf_{x\in\R}|E\mathbin{\triangle}(I+x)|^2
 \qquad(|E|=T).
\end{equation}
Only intervals give equality in Corollary~\ref{ogan}. No smaller
positive exponent can replace $2$ uniformly over sets of length $T$.
\end{theorem}

\section{A local energy identity}
We first give the direct proof of Theorem~\ref{sim}. It only uses
finite matrices, Fourier transformation and a scalar factorization.
The change of variables is related to the spectral representation
of the multi-interval finite Hilbert transform \cite{CH}. A related
operator-theoretic description uses inner functions. Chalendar,
Garcia, Ross and Timotin \cite[Theorem~7.2]{CGRT} realize a
measurable set on the circle as the inverse image of an arc
of equal measure. Strouse, Timotin and Zarrabi
\cite[Propositions~2.2--2.3]{STZ} give the associated unitary
decomposition. Here the rank-one family produces an explicit
nonnegative remainder on each finite frequency segment. We
will use its vanishing to prove strictness.

\subsection{One spectral parameter}
Take $E=\bigcup_{j=1}^p[a_j,b_j]$ with strictly alternating
endpoints. Partial fractions give
\[
 \prod_j\frac{z-b_j}{z-a_j}=1-T\sum_j\frac{e_j^2}{z-a_j}
\]
for a real unit vector $e$ with all entries positive.
Indeed the residues are negative by interlacing, and their sum is
$-T$ by expansion at infinity. Put
\[
 A=\operatorname{diag}(a_1,\ldots,a_p),\qquad
 P=ee^*,\quad Q=1-P,\quad M(u)=A+uP,\quad 0\le u\le T.
\]
By the determinant lemma, $M(T)$ has spectrum $\{b_j\}$.
The ordered eigenvalues $x_j(u)$ are simple. For $u>0$ they are
the successive solutions of $u\sum e_i^2/(x-a_i)=1$, one between
each two poles and one to the right. Choose real unit eigenvectors
$v_j(u)$ with $\alpha_j(u)=e^*v_j(u)>0$.
The secular equation prevents a zero overlap, also at $u=0$ by
the choice of $e$. Differentiation gives $x_j'(u)=\alpha_j(u)^2$.
Thus $x_j$ increases from $a_j$ to $b_j$ and
\[
 F(u)=\sum_j v_j(u)\alpha_j(u) f(x_j(u))
\]
is a unitary change from $L^2(E)$ to $L^2(I,\C^p)$. In particular
$\one_E$ gives the constant vector $e$ on $I$.

\subsection{Energy on a triangle}
Define a vector for $s,t\in\R$ by
\[
 Z(s,t)=\frac{1}{\sqrt{2\pi}}\int_0^T
           \e^{-isu}\exp(-itM(u))F(u)\dd u .
\]
It satisfies $Z(s,0)=\widehat F(s)$ and $e^*Z(0,t)=\widehat f(t)$.
For the latter equality, expansion in eigenvectors gives the Jacobian
$\alpha_j^2=x'_j$ exactly. All derivatives exist by compact support.
The differential equation and its real energy balance are
\[
 \partial_t Z=-iAZ+P\partial_s Z,\qquad
 \partial_t\norm Z^2=\partial_s|e^*Z|^2 .
\]
Integrate on $s,t\ge0$, $s+t\le R$. The horizontal and vertical
sides give the two partial energies. On the sloping side only the
orthogonal component remains. Precisely,
\begin{equation}\label{flux}
 \int_0^R\left(\norm{\widehat F(s)}^2-|\widehat f(s)|^2\right)\dd s
 =\int_0^R\norm{QZ(R-t,t)}^2\dd t .
\end{equation}
Replacing $(s,t)$ by $(-s,-t)$ proves the negative version.
Both total energies agree by Plancherel and unitarity, so the two
inequalities at infinity have to be equalities.

For strictness suppose $p>1$ and the right side vanishes.
Analyticity gives $QZ(R-t,t)=0$ for every real $t$.
The latter vector is the Fourier transform in the variables
$y_j(u)=x_j(u)-u$ of a sum of vector densities. Now
$y'_j=-\norm{Qv_j(u)}^2<0$ since all overlaps are positive
and $p>1$. At the same $y$ on two different branches,
$Qv_j(u)$ and $Qv_k(v)$ are orthogonal. Indeed these eigenvectors
solve the equations for $A-uQ$ and $A-vQ$ at eigenvalue $y$,
so subtraction gives $(u-v)v_j(u)^*Qv_k(v)=0$, and $u\ne v$.
Consequently, writing the Fourier densities by substitution and
using Plancherel gives
\[
 \int_{\R}\norm{QZ(R-t,t)}^2\dd t=
 \sum_j\int_0^T\frac{\norm{Qv_j(u)}^2}{|y'_j(u)|}
                  |v_j(u)^*F(u)|^2\dd u=\norm F_2^2 .
\]
This forces $f=0$. The negative version is identical.
For indicators these computations already prove the comparison
for finite unions without any factorization.

\subsection{A single scalar function}
For a vector $F\in L^2(I,\C^p)$ we can realize
$\norm{\widehat F}^2$ as $|\widehat g|^2$ with scalar $g$ supported
on $I$. Indeed approximate $F$ by its averages on $m$ equal cells.
The Fourier transform of this step function is a common scalar
cell factor times a vector polynomial in $\e^{-itT/m}$ of degree
at most $m-1$. By the Fej\'er--Riesz factorization the squared
norm of this polynomial is the modulus squared of one scalar
polynomial of degree at most $m-1$. Taking its coefficients as the
new cell values gives a scalar $g_m$ realizing the desired density
at the step level. The $g_m$ are bounded by Plancherel, so take a
weakly converging subsequence in $L^2(I)$. Evaluation of the
Fourier transform at every real frequency is weakly continuous on
this space. The corresponding vector approximants converge strongly.
Thus the weak limit $g$ has exactly the claimed density.

Finally, arbitrary $E$ of length $T$ can be approximated in measure
by finite unions $E_n$ of the same length, by regularity and a length
adjustment. Then $f\one_{E_n}\to f$ strongly in $L^2$.
Take a weak limit of the resulting $g_n$ on $I$.
Pointwise convergence and the uniform Fourier bound from
Cauchy--Schwarz pass both inequalities in \eqref{simineq} to the
limit for every finite $R$. Together these give $\norm g_2\ge\norm f_2$.
Weak lower semicontinuity gives the reverse inequality, proving also
equality on each half-line. For indicators take $f_n=\one_{E_n}$
and $g_n=\one_I$ throughout. This proves Theorem~\ref{sim}.
\hfill$\square$

\section{Equality and stability for indicators}
For real $0\le u\le1$ of finite integral put
\[
 K(x)=\int_0^R\cos(tx)\dd t,\quad
 J(u)=\int_0^R\left|\int u(x)\e^{-itx}\dd x\right|^2\dd t
     =\langle u,K*u\rangle .
\]
Write $J(E)$ for $J(\one_E)$ and $j(m)=J([0,m])$.
Then $J$ is $\pi$ times the energy in the symmetric band.
The kernel $K$ is bounded, continuous, tends to zero at infinity and
is Lipschitz. Direct integration yields
\begin{equation}\label{mass}
 j(m)=2m\int_0^{Rm}\frac{1-\cos s}{s^2}\dd s,\qquad
 j'(m)=2\Si(Rm),\qquad
 \Si(x)=\int_0^x\frac{\sin s}{s}\dd s .
\end{equation}
In particular $j$ is strictly increasing, $j'(m)>0$ for $m>0$,
and $j$ is strictly superadditive for positive arguments since
$j(m)/m$ is strictly increasing.

\subsection{All maximizing sets are intervals}
We use the level-set reduction of \cite[Proposition~1 and
Corollary~1]{Oga}, identifying the threshold from \eqref{mass}.
Suppose $J(E)=j(T)$, and put $V=K*\one_E$.
For $A\subset E$ of measure $s$, comparison after removing $A$ gives
\[
 2\int_A V\ge j(T)-j(T-s)+J(A).
\]
The corresponding comparison after adding $A$ disjoint from $E$
gives $2\int_A V\le j(T+s)-j(T)-J(A)$. By taking subsets of
arbitrarily small positive measure we obtain
$V\ge j'(T)/2$ on $E$ and $V\le j'(T)/2$ on its complement, almost
everywhere. The function $V$ is real analytic by the compact frequency
integral and tends to zero at infinity. Its level set at the positive
threshold is finite. Hence $E$ is a finite union of intervals.
Strictness in \eqref{flux} now leaves just one.

\subsection{Compactness up to translations}
We detail the qualitative compactness needed for a global lower bound.
First, $J(u)\le j(m)$ whenever $0\le u\le1$ and $\int u=m$.
Indeed the integral of $u(K*u)$ is bounded above by the supremum of
$\int_B K*u$ over $|B|\le m$, by filling the largest positive
levels of $K*u$ first. This last assertion follows by taking the top
$m$ units of measure of the positive part, splitting a level set
if needed, or all the positive set if shorter. Cauchy--Schwarz in the
frequency band and Corollary~\ref{ogan} give an upper bound
$\sqrt{j(m)J(u)}$ for the supremum. A maximizing $u$ must be an
indicator. Otherwise some bounded set of positive measure has
$\epsilon\le u\le1-\epsilon$. Add and subtract a small nonzero
bounded perturbation of mean zero supported there. The average
of the two energies strictly increases, since a nonzero compactly
supported perturbation has an entire Fourier transform and positive
band energy.

Let $|E_n|=T$ with $J(E_n)\to j(T)$. Because $K$ is bounded
and vanishes at infinity, there are translations keeping a fixed
positive amount of mass in some bounded interval. Otherwise splitting
the double integral into $|x-y|\le M$ and its complement would give
$J(E_n)\to0$ on a subsequence. After translation take a weak
$L^2$ limit $u$ of the indicators, passing to a subsequence.
Testing against bounded sets gives $0\le u\le1$ and $0<m=\int u\le T$.

For a fixed $M$, on $[-M,M]$ the restricted indicators have energies
converging to the energy of $u\one_{[-M,M]}$ by pointwise convergence of
their Fourier transforms and dominated convergence. Their masses
converge to $m_M=\int_{-M}^M u$. The remaining energy outside this
interval is at most $j(T-m_M)+o(1)$. In the interaction between the
two parts, the inner portion with $|x|\le M/2$ contributes in absolute
value at most $T^2\sup_{|s|\ge M/2}|K(s)|$ before doubling.
The rest contributes at most $T\norm K_\infty(m_M-m_{M/2}+o(1))$.
Let $n\to\infty$ and then $M\to\infty$. We obtain
\[
 j(T)\le J(u)+j(T-m)\le j(m)+j(T-m).
\]
Strict superadditivity gives $m=T$. The equality analysis then
identifies $u$ as an interval indicator. The norms converge, so the
indicators converge strongly, or equivalently in symmetric difference.

\subsection{The local estimate}
Center $I$ at zero and write $V_0=K*\one_I$, $\tau=\Si(RT)$.
There exists $\kappa>0$ depending on $R,T$ such that $V_0-\tau$
is positive in the interior, negative outside, and
\begin{equation}\label{pointwise}
 |V_0(x)-\tau|\ge\kappa\min(1,\abs{|x|-T/2}).
\end{equation}
Indeed integration of $K$ reduces the two strict signs to
$\Si(a+b)<\Si(a)+\Si(b)$ for $a,b>0$.
For $0<b<\pi$ and $0<a<\pi$, compare the integrands on $[0,b]$
and $[a,a+b]$ using strict decrease on $[0,\pi]$ and nonpositivity
on $[\pi,2\pi]$. For $0<b<\pi\le a$, the latter integral is at
most $b/\pi$, whereas $\Si(b)/b\ge\Si(\pi)/\pi>1/\pi$.
Interchange $a,b$ if needed.
If $a,b\ge\pi$, integration by parts gives
$\Si(a+b)-\Si(a)\le 2/a$ and
$\Si(b)\ge\Si(\pi)-2/\pi\ge 1-1/\pi>2/\pi$.
Here $\Si(\pi)\ge1+1/\pi$ follows by using the linear bound for
sine up to $\pi/2$ and bounding $1/s$ below by $1/\pi$ after that.
Finally $V_0'(T/2)=K(T)-K(0)<0$.
Continuity and decay complete \eqref{pointwise}.

Translate $E$ so that zero is a median of its mass. Set
$\psi=\one_E-\one_I$, $\delta=\norm\psi_1$ and
$D=\int |\psi(x)|\min(1,\abs{|x|-T/2})\dd x$.
Each half-line has integral zero for $\psi$. Subtracting the kernel
value at its corresponding endpoint on each half-line gives
\[
 |J(\psi)|\le C\delta D,\qquad
 j(T)-J(E)\ge 2\kappa D-C\delta D .
\]
Here the quadratic form $J$ is also used on signed functions and
$C=\max(\operatorname{Lip} K,2\norm K_\infty)$ suffices.
When $\delta\le1$, distance less than $\delta/8$ from either endpoint
covers length at most $\delta/2$, so $D\ge\delta^2/16$.
If a set tends to an interval in measure, any median tends to the
center of that interval after the same translation. In fact the
distribution functions differ uniformly by at most the symmetric
difference. Thus the local estimate applies to every maximizing
sequence after translation. If \eqref{quant} failed, a sequence with
positive distance and ratio tending to zero would be maximizing since
the distance is at most $2T$, contradicting compactness and the local
estimate. For $0<h<T/2$, the set $[0,T-h]\cup[T,T+h]$ has minimum
symmetric difference $2h$ with any length-$T$ interval. Its deficit
is $O(h^2)$ by Lipschitz continuity of $K*\one_{[0,T]}$ and boundedness
of $K$. This proves Theorem~\ref{rigid}. \hfill$\square$

\section{A discrete proof of the two indicator conjectures}
We give the discrete argument used in the formalization. Its
scalar circle bound is a known coefficient inequality. We give
the precise correspondence after \eqref{arcs}.
Take strictly interlacing angles
$a_1<b_1<a_2<\cdots<a_n<b_n<a_1+2\pi$ and put
\[
 T=\sum_j(b_j-a_j),\quad A_j=\e^{ia_j},\quad B_j=\e^{ib_j},\quad
 r=\e^{iT}.
\]
For every integer $m\ge1$ we will prove
\begin{equation}\label{arcs}
 \sum_{k=1}^m\frac{|\sum_j(B_j^k-A_j^k)|^2}{k^2}
 \le \sum_{k=1}^m\frac{|r^k-1|^2}{k^2}.
\end{equation}
This is a special case of Abdul-Hadi \cite[Section~9.2, (34)]{AH}.
Indeed, for the union $E$ of the indicated arcs, the real function
$2\one_E-1$ has mean $s=T/\pi-1$. Its $k$th Fourier coefficient
has modulus $|\sum_j(B_j^k-A_j^k)|/(\pi k)$ for $k\ge1$.
Since $\sin^2(k\pi(1-s)/2)=\sin^2(kT/2)$, substitution gives
\eqref{arcs}. We include the following matrix proof to exhibit
the finite energy balance behind the inequality.

\subsection{Interlacing on the circle}
Define
\[
 w_j=\frac{\sin((b_j-a_j)/2)}{\sin(T/2)}
       \prod_{\ell\ne j}\frac{\sin((b_\ell-a_j)/2)}
                                  {\sin((a_\ell-a_j)/2)} .
\]
Each weight is positive since the two sines in each ratio have the
same sign. Factoring each difference of exponentials gives
\[
 \prod_j\frac{x-B_j}{x-A_j}
   =1+(1-r)\sum_j\frac{A_jw_j}{x-A_j}.
\]
Evaluate at zero to obtain $\sum w_j=1$. In the finite Hilbert space
with weights $w_j$ let $\ell(v)=\sum w_jv_j$, $P v=\ell(v)\one$,
$Q=1-P$ and $D=\operatorname{diag}(A_j)$.
For complex $z$ put $U(z)=D(Q+zP)$. Then $U(1)=D$ and $U(r)$
has eigenvalues $B_j$. Indeed at $x=B_j$ the partial fractions give
$(1-r)\ell(v^{(j)})=1$ for $v_i^{(j)}=A_i/(A_i-B_j)$, from which
$U(r)v^{(j)}=B_jv^{(j)}$. Distinct eigenvalues give a basis.

\subsection{A finite energy balance}
Integrate along the straight chord from $1$ to $r$, defining
\[
 V_{s,t}=\int_1^r z^s U(z)^t D\one\dd z ,
 \qquad E_{s,t}=\norm{V_{s,t}}^2,\quad
 M_{s,t}=|\ell(V_{s,t})|^2,\qquad s,t\ge0
\]
for integer $s,t$. Then $M_{s,t}\le E_{s,t}$ and
\[
 V_{s,t+1}=D(Q V_{s,t}+P V_{s+1,t}),\quad
 E_{s,t+1}=E_{s,t}-M_{s,t}+M_{s+1,t}.
\]
The initial energies are $E_{s,0}=|(r^{s+1}-1)/(s+1)|^2$.
Cyclicity of the trace gives
\[
 \frac{\dd}{\dd z}\tr U(z)^{t+1}
  =(t+1)\ell(U(z)^t D\one),\qquad
 \ell(V_{0,t})=\frac{\sum_j(B_j^{t+1}-A_j^{t+1})}{t+1}.
\]
Summation of the balance gives the exact formula
\[
 \sum_{s=0}^{m-1}E_{s,0}-\sum_{t=0}^{m-1}M_{0,t}
  =\sum_{s+t=m-1}(E_{s,t}-M_{s,t})\ge0 .
\]
This proves \eqref{arcs}. Weak inequalities between the endpoints
follow by perturbing consecutive endpoints by strictly increasing
multiples of a small positive number and passing to the limit,
provided the span and sum of lengths are each strictly below $2\pi$.

\subsection{Passage to the line}
Given fixed real endpoints and $R>0$, multiply every endpoint by
$\delta=R/m$ and let $m\to\infty$. Both span conditions hold eventually.
Divide \eqref{arcs} by $\delta$. This gives a comparison of right
Riemann sums with mesh $\delta$ for the integrands in \eqref{alt}
on $[0,R]$. Both have continuous extensions at zero.
The limit proves the positive-band comparison. Indicator densities
are even, so it also gives the symmetric band. For an arbitrary
set of finite positive length approximate from within and without
by a compact and an open set. A sufficiently fine grid yields a
finite union covering the compact set and contained in the open set.
The indicator transforms differ uniformly by at most the measure
of the symmetric difference before Fourier normalization, and the
lengths converge. This proves the measurable version.

For \eqref{alt}, the formal proof replaces Plancherel by the following
calculation. The energy of a single difference
$(\e^{itx}-\e^{ity})/t$ over $t>0$ is $C|x-y|$ by scaling, with
$C=\int_0^\infty|1-\e^{it}|^2t^{-2}\dd t<\infty$.
Polarizing, the integrated real cross term of intervals $[a,b]$
and $[c,d]$ is
\[
 \tfrac12 C\big(|b-c|+|a-d|-|b-d|-|a-c|\big).
\]
It vanishes for intervals disjoint except possibly for endpoints.
The total energies are equal, giving the reverse comparison on
the complement. The argument explicitly proves integrability.

\subsection{A short classical route to the scalar bound}
For comparison we give the subordination proof in
\cite[Section~9.2]{AH}, with the indicator normalization used
here. Its coefficient step is due to Rogosinski \cite{Rog}. Take
any measurable arc union $E$ of length $T\in(0,2\pi)$.
Let $H_E$ be the analytic function whose real part is the Poisson
extension of $\one_E$ and whose value at zero is $T/(2\pi)$.
It takes values in the vertical strip $0<\Re z<1$. For an arc
$I$ of the same length, $H_I$ maps the disk conformally onto the
strip. Indeed a M\"obius transformation taking the endpoints to
zero and infinity sends the disk to a half-plane. A branch of
its logarithm, followed by an affine map, gives precisely these
boundary real parts and normalization. Therefore $H_E=H_I\circ\phi$
for a disk map fixing zero. Subordination contracts the squared
sum of the first $m$ Taylor coefficients. To see this, truncate $H_I$
at degree $m$ to a polynomial $p$. The coefficients of $p\circ\phi$
through degree $m$ are unchanged. The harmonic extension of the
boundary values of $|p|^2$ majorizes $|p|^2$ in the disk.
After composition with $\phi$ it is harmonic with the same value
at zero. Taking circular means and then radii tending to one proves
the asserted contraction by orthogonality. The positive-degree
coefficients of $H_E$ are twice the Fourier coefficients of $\one_E$,
giving \eqref{arcs} after cancellation of the common factor.
This reduction is a reason to distinguish the new application under
discussion from the much older coefficient inequality.

\section{Verification and scope}
\begingroup\raggedright
The accompanying Lean~4.24.0 files use Mathlib in namespace
\texttt{Concentration}. In \texttt{Oganesyan.lean}, the declarations
\texttt{oganesyan\_one} and \texttt{oganesyan\_two} give the
frequency scaling and the alternating indexing in \cite{Oga}.
The first uses a Borel set and includes the zero-measure case.
In \texttt{CompletedIndicator.lean}, the declaration
\texttt{oganesyan\_one\_completed} treats a set null-measurable
for Lebesgue volume. It replaces the set by a Borel representative
and uses equality of the integrals under almost-everywhere equality
of their domains. Endpoints of the half-open intervals have measure
zero. The formal result concerns the indicator comparison and its
alternating form. The vector comparison, strictness, quantitative
stability and classical subordination argument are proved analytically.
\par\endgroup

\medskip
\noindent\textit{Research methods.}
OpenAI Codex assisted with the mathematical arguments, literature
search, counterexample tests, and preparation of the text.
The author assumes responsibility for the statements and proofs.

\section{Three conjectures}\label{sec:future}
We start with a moderate extension of the stability estimate,
then ask a short but apparently harder question about freely
chosen harmonics. The final conjecture is proposed as a challenge
for AI-assisted mathematics. It asks how a time window interacts with
a simultaneous choice of frequency window.

On the line we normalize $|E|=1$ by dilation, put $I=[0,1]$ and write
$d(E)=\inf_{a\in\R}|E\mathbin{\triangle}(I+a)|$.
We use $J$ and $j$ at bandwidth $R$ as in \eqref{mass}.

\begin{conjecture}[The endpoint for widely separated pieces]\label{cj:split}
For $R\ge3$ put
\[
 C_R=\inf_{|E|=1,\ d(E)>0}\frac{j(1)-J(E)}{d(E)^2}.
\]
Let $R_*\in(3,4)$ be the unique solution of $j(1)/R=3/4$ as
$R$ varies. Then $C_R=j(1)/4$ exactly when $3\le R\le R_*$.
\end{conjecture}

The ratio $j(1)/R$ is the running average of
$(\sin(t/2)/(t/2))^2$, strictly decreasing up to $2\pi$.
The crossing lies between $3.34260$ and $3.34261$ by integrating the
cosine series through degrees $22$ and $24$ in $K$. Equal pieces sent
far apart give
$C_R\le j(1)/4$. To see why this bound must cease to be sharp,
take $E_n=\bigcup_{\ell=0}^{n-1}[D\ell,D\ell+1/n]$ with $D>1$.
Here $d(E_n)=2(1-1/n)$, so sharpness requires
$nJ(E_n)/R\le(2-1/n)j(1)/R$.
If $2\pi<RD<4\pi$, the Fej\'er kernel gives
$nJ(E_n)/R\to 3\pi/(RD)$, counting one interior peak and half the
peak at zero. For $R_*<R<2\pi$, let $RD$ approach $2\pi$ from above
to contradict the required bound. For $R\ge2\pi$ use arbitrarily
distant pieces and $j(1)<\pi$. At the proposed endpoint the leading
terms agree, so a bound uniform in the number and placement of the
pieces must resolve a finite-size correction.

\begin{conjecture}[Energy in arbitrary harmonics]\label{cj:harmonics}
If $A\subset\R/(2\pi\Z)$ is measurable of length $\pi$ and $\Lambda$ consists of
$m\ge1$ distinct positive integers, then
\[
 \sum_{k\in\Lambda}\left|\int_A\e^{ikx}\dd x\right|^2
 \ \le\ 4\sum_{j=1}^m(2j-1)^{-2}.
\]
\end{conjecture}

A semicircle and the first $m$ odd frequencies give equality.
Inequality~\eqref{arcs} proves the conjecture for
$\Lambda\subset\{1,\ldots,2m\}$. The same holds for any common
integer dilation of such a set, by averaging the indicator over the
fibres of the covering map and applying the strip argument to this
$[0,1]$-valued function. For sparse frequencies the truncation in the
subordination proof has to reach $\max\Lambda$, which can be arbitrarily
large even for fixed $m$.

\begin{conjecture}[Majorization for arbitrary time and frequency windows]\label{cj:kyfan}
Let $X,Y\subset\R$ be measurable sets of length one, $I=[0,1]$ and $c>0$.
Write $\nu_j(X,Y;c)$, in decreasing order with multiplicity, for the
squared singular values of
\[
 G_c:L^2(Y)\longrightarrow L^2(X),\qquad
 (G_c h)(x)=\int_Y \e^{icxy}h(y)\dd y .
\]
Then for every integer $k\ge1$,
\[
 \sum_{j=1}^k\nu_j(X,Y;c)\le \sum_{j=1}^k\nu_j(I,I;c).
\]
\end{conjecture}

We have $\sum_j\nu_j=\norm{G_c}_{\mathrm{HS}}^2=1$.
Multiplication by $c/(2\pi)$ converts these numbers
to the concentration eigenvalues for time window $X$ and frequency
window $cY$. The first eigenvalue comparison for compact windows was
posed by Izu and Lakey \cite[Problem~1(i)]{IL}. The prefix sums would give a common
maximizer of the total concentration of $k$ orthonormal functions
for every $k$, hence also of $\sum_j\Phi(\nu_j)$ for every convex
$\Phi:[0,1]\to\R$ with $\Phi(0)=0$ and finite right derivative at zero.

For fixed bounded windows the first nonzero term in the missing energy
supports this prediction. Put $h_k(Z)=\min_p\int_Z|p|^2$ over monic
polynomials of degree $k$. As $c\downarrow0$,
\[
 1-\sum_{j=1}^k\nu_j(X,Y;c)
 =\frac{c^{2k}}{(k!)^2}h_k(X)h_k(Y)+O(c^{2k+1}).
\]
Indeed in the $r$th exterior power of the exponential series the first
surviving degrees are $0,\ldots,r-1$. Gram--Schmidt gives the leading
norm $\prod_{j=0}^{r-1}c^j\sqrt{h_j(X)h_j(Y)}/j!$. Take the ratio
at $r=k+1,k$ and bound the remaining tail by the squared
Hilbert--Schmidt error of truncation through degree $k$.
Moreover $h_k(Z)\ge h_k(I)$, strictly for nonintervals.
Projecting a nonreal root onto the real axis strictly improves
the integral. Moving each real root $a$ to
$|Z\cap(-\infty,a]|$ contracts each factor when the same map sends
$Z$ to $I$ in measure. Equality forces distances to a root to be
preserved almost everywhere, so $Z$ fills its convex hull.

The difficulty is that replacing just one window can decrease the
optimum. Keep $X=[0,1/2]\cup[1,3/2]$ fixed but let $Y$ vary with $c$
so that $cY$ consists of two intervals
of length $c/2$ centered at $0$ and $2\pi$. On $L^2(X)$ the kernel of
$G_cG_c^*$ tends uniformly to $(1+\e^{2\pi i(x-x')})/2$ as $c\downarrow0$.
Thus the top eigenvalue tends to $(1+2/\pi)/2$, while replacing $X$
by $I$ with the same frequency window gives limit $1/2$.
This rules out rearranging the windows one at a time even for $k=1$.
A counterexample would exhibit an advantage from fragmentation that
only appears when both windows are free.

\end{document}